\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,urlcolor=blue!45!black,citecolor=blue!45!black]{hyperref}
\usepackage{microtype}
\usepackage{enumitem}
\setlist{itemsep=0.18em,topsep=0.35em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\abs}[1]{\left|#1\right|}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Tr}{Tr}

\title{Exponential dynamical localization for the two-dimensional Anderson model with Gaussian-smoothed disorder}
\author{Sayed Barez}
\hypersetup{pdftitle={Exponential dynamical localization for the two-dimensional Anderson model with Gaussian-smoothed disorder},pdfauthor={Sayed Barez}}
\date{4 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove exponential dynamical localization throughout the spectrum
of the square-lattice Anderson model with independent, identically
distributed site potentials of law $Y+\sigma Z$, where $Y$ is bounded,
$Z$ is an independent standard Gaussian, and $\sigma>0$ is arbitrary.
The expected total variation of the mixed spectral measure decays
exponentially in the separation of the two sites. Almost surely the
spectrum is $\R$, the spectral type is pure point, and the eigenvalues
are simple with exponentially decaying eigenfunctions. The proof
adapts a resonant-cell multiscale argument from uniform to
Gaussian-smoothed disorder. In particular, it establishes fixed-energy
fractional-moment decay on finite tori under the original independent
site law. The full-spectrum localization theorem is formalized in
Lean 4. We also give an explicit sufficient strong-disorder threshold
by a direct argument and a lower bound on the size of a centered
finite-volume test square at the pure Gaussian band center.
\end{abstract}

\section{The model and the claim}
Let $Z_i$ be independent standard Gaussian variables, and let $Y_i$
be independent, identically distributed real variables with
$|Y_i|\le B$ almost surely. Assume the families are independent.
Fix $\sigma>0$, put $V_i=Y_i+\sigma Z_i$, and let
\[
 (H\psi)(i)=\sum_{|j-i|_1=1}\psi(j)+V_i\psi(i),
 \qquad i\in\Z^2.
\]
The diagonal multiplication operator is self-adjoint on its natural
domain and has a core of finitely supported vectors. The bounded hopping
operator preserves self-adjointness on that domain in $\ell^2(\Z^2)$.
For Borel $I\subset\R$ write $\mu_{xy}(I)=
\langle\delta_x,\mathbf1_I(H)\delta_y\rangle$.

\begin{theorem}[Full spectrum at every positive Gaussian strength]\label{t:all}
For every $\sigma>0$ and every bounded additive law $Y$ as above,
there are constants $C<\infty$ and $m>0$, depending on the fixed site
law, such that
\begin{equation}\label{eq:efc}
 \E\abs{\mu_{xy}}(\R)
 =\E\sup_{\substack{f:\R\to\C\ \mathrm{Borel}\\ \|f\|_\infty\le1}}
    \abs{\langle\delta_x,f(H)\delta_y\rangle}
 \le C\exp(-m|x-y|_1).
\end{equation}
Consequently the supremum in time of each polynomial spatial moment of
a wave packet initially supported at one site has finite expectation.
Almost surely $\operatorname{spec}H=\R$, the spectral type is pure
point, and every eigenvalue is simple with an exponentially decaying
eigenfunction.
\end{theorem}
\begin{proof}
Proposition~\ref{p:torus} gives the fixed-energy estimate
\eqref{e:torus}, with the common choice $q=1/64$ for all energies.
Section~\ref{sec:energy} turns it into a strict finite-volume
criterion locally in energy, then combines a compact energy
cover with the two tails. Section~\ref{sec:spectral} passes the
result to the spectral measures and the dynamics of $H$. The
infinite-volume conclusions are verified together in the Lean
companion~\cite{GaussianLean}.
\end{proof}

\begin{theorem}[Direct full-spectrum bound at strong disorder]\label{t:main}
The conclusions of Theorem~\ref{t:all} also follow by the direct
method of Section~\ref{sec:direct} if for some $0<s<1$,
\begin{equation}\label{e:strong}
 3\,c_s(\sigma)<1,\qquad
 c_s(\sigma)=\frac{\Gamma((1-s)/2)}{2^{s/2}\sqrt{\pi}\,\sigma^s}.
\end{equation}
In particular, $\sigma>9\Gamma(1/4)^2/(\sqrt{2}\,\pi)$ suffices.
\end{theorem}

\begin{proposition}[Tails and the finite-volume criterion]\label{p:bulk}
For every $\sigma>0$, there is $E_0<\infty$ such that
$\E|\mu_{xy}|(F)\le C e^{-m|x-y|_1}$ on $F=\{E:|E|>E_0\}$.
For the same fixed site law, if \eqref{e:torus} holds at each
$E\in[-E_0,E_0]$ at a common exponent $q\in(0,1/32)$, then the
full-spectrum conclusions of Theorem~\ref{t:all} hold. Here $E_0$
is chosen for $p=q/2$ as in Section~\ref{sec:energy}.
\end{proposition}

The direct strong-disorder proof and the tail bound use only the
Gaussian-smoothed site law and the fractional-moment method.

The scaling theory of Abrahams, Anderson, Licciardello and
Ramakrishnan predicts the absence of a metallic phase in two
dimensions~\cite{Scaling}. The observable in~\eqref{eq:efc} controls
the amplitude for transport from $y$ to $x$ at any time, by taking
$f(E)=e^{-itE}$. For $Y=0$ this addresses the Gaussian localization question in
Problem~012 of the \emph{Problems in Physics} catalogue~\cite{Catalogue}.
Its lattice-Laplacian convention gives the same localization statement:
the bipartite sign change $\psi(i)\mapsto(-1)^{i_1+i_2}\psi(i)$
reverses the sign of the hopping, and adding $4I$ translates energy.

The proof of the bulk estimate adapts the finite-volume mechanism in
Sections 3--10 of the September 2026 OpenAI preprint~\cite{OAI}.
Its Theorem 10.1 gives exponential decay of fractional moments at
each fixed interior real energy in a finite torus with \emph{uniform}
site energies. The adaptation establishes the local and multiscale
comparisons for the unbounded Gaussian-smoothed law. Numbered
references to the uniform argument use the September version in the
bibliography.
There is an exact mixture representation for a centered Gaussian
density $\phi_\sigma$: draw a half-width $h>0$ with density
$-2h\phi_\sigma'(h)$ and then draw uniformly on $[-h,h]$. Indeed the
resulting density at $v$ is
$-\int_{|v|}^{\infty}\phi_\sigma'(h)\,dh=\phi_\sigma(v)$.
Independent Gaussian sites require independent copies of the
half-width. Sharing one half-width across the lattice would instead
give $\operatorname{Cov}(V_x^2,V_y^2)=\operatorname{Var}(h^2)/9>0$
for $x\ne y$. Conditioning on the independent widths therefore leaves
an inhomogeneous model outside the statement of~\cite[Theorem 10.1]{OAI}.
The constants in the localization theorem may deteriorate as
$\sigma\downarrow0$. For example, $Y$ may take the two values $-1$ and
$1$ with equal probability, provided the independent Gaussian component
has positive variance.

\paragraph{Earlier work and the contribution here.}
For uniform single-site disorder on $[-h,h]$, $0<h\le1$, the anonymous
20 October preprint~\cite[Theorem 1.1]{Oct} already derives full-spectrum
dynamical localization from the fixed-energy torus estimate. Its proof
cuts a torus to obtain a strict box test, covers the energy interval,
and passes from finite-volume spectral measures to the lattice.
Lai and Yang also point out the eigenvector consequence for the uniform
law~\cite[p.\ 2]{LY}. We use the October argument in
Sections~\ref{sec:energy}--\ref{sec:spectral}. The work specific to
the present distribution is to replace the bounded-law inputs of the
torus proof and to control both tails of an unbounded spectrum.

\section{A full-spectrum bound from the Gaussian inverse moment}\label{sec:direct}
\begin{proof}[Proof of Theorem~\ref{t:main}]
Use the deleted-site expansion of the fractional-moment method
\cite{Schenker}. If $Z$ is standard Gaussian, an interval of given
length has maximum Gaussian mass when centered at zero. This follows
by differentiating its probability with respect to its midpoint.
Integrating the resulting bound on
$\Prob(|\sigma Z-b|^{-s}>u)$ over $u>0$, and using
$|v-a|\ge|v-\operatorname{Re}a|$ for real $v$, gives
\[
 \sup_{a\in\C}\E|Y+\sigma Z-a|^{-s}\le
 \E|\sigma Z|^{-s}=c_s(\sigma).
\]
Here we condition on $Y$ before centering the interval. The final
equality is the Gaussian integral with substitution $u=z^2/2$.

For a finite Dirichlet region $\Lambda$ and $\operatorname{Im}z>0$,
write $G_\Lambda=(H_\Lambda-z)^{-1}$. After conditioning on the other
sites, the diagonal entry at $x$ has form $(V_x-a)^{-1}$, with $a$
fixed. For $x\ne y$, the Schur complement gives
\[
 G_\Lambda(x,y)=-G_\Lambda(x,x)
 \sum_{\substack{u\sim x\\u\in\Lambda\setminus\{x\}}}
       G_{\Lambda\setminus\{x\}}(u,y).
\]
The deleted entries are independent of $V_x$. Subadditivity at
exponent $s$ and conditional integration cost at most $c_s(\sigma)$
at each visited site. Stop when the path reaches $y$, where the
diagonal moment costs the same factor. Paths that cannot reach $y$
contribute zero. Removing each visited site makes the expansion finite
and the contributing paths self-avoiding. A path of $k\ge1$ edges
uses $k+1$ sites. There are at most $4\cdot3^{k-1}$ such paths
starting at $x$. Thus, writing $c=c_s(\sigma)$ and $d=|x-y|_1$,
\[
  \E|G_\Lambda(x,y)|^s
  \le \frac{4c}{3}\sum_{k\ge d}(3c)^k
  =\frac{4c}{3(1-3c)}(3c)^d,\qquad x\ne y .
\]
The diagonal moment is at most $c$. Fatou's lemma gives the same
bound at each fixed real energy as the imaginary part decreases to
zero, since the finite determinant vanishes with probability zero.
The constants are uniform in the energy and the finite region. Apply
\cite[Eq.~(A.6)]{ASFH} and the exhaustion in
Section~\ref{sec:spectral}; bounded density and finite positive moments
hold for the site law. That section also proves the consequences for
transport and spectral type. Substituting $s=1/2$ gives the displayed
sufficient disorder strength.
\end{proof}

\section{Local probability estimates}
Let $\rho$ be the density of $V_i$, $g=\log\rho$, and
$K=\sigma^{-2}$. For fixed $B$ and $\sigma$, constants below may
depend on the site law. We will always fix the real energy before
choosing the scales of the source construction.

\begin{lemma}\label{l:shift}
The density is bounded, smooth, strictly positive, and satisfies
\[
 \rho(v)\le C e^{-v^2/(4\sigma^2)},\qquad
 |g'(v)|\le(|v|+B)/\sigma^2,\qquad g''(v)\ge-K.
\]
For $r_t(x)=\rho(x-t)/\rho(x)$ one has
\begin{equation}\label{e:shift}
 \int r_t^2\,\rho\,dx\le e^{Kt^2},\qquad
 \prod_{i=1}^M r_t(x_i)
 \ge \exp\left(-t\sum_{i=1}^M g'(x_i)-MKt^2/2\right).
\end{equation}
\end{lemma}
\begin{proof}
Differentiation of the Gaussian convolution gives
$g'(v)=-(v-\E[Y_i\mid V_i=v])/\sigma^2$ and
$g''(v)=-\sigma^{-2}+\sigma^{-4}\operatorname{Var}(Y_i\mid V_i=v)$.
The tail bound follows from $(v-y)^2\ge v^2/2-y^2$.
Semiconvexity gives
$2g(x-t)-g(x)-g(x-2t)\le Kt^2$. Exponentiating and integrating
proves the first part of~\eqref{e:shift}; the one-sided tangent
inequality at $x$ proves the second.
\end{proof}

\begin{lemma}\label{l:boxes}
In the fixed linear coordinates of each three-site corner in
Section 4 of~\cite{OAI}, there is a countable partition into
bounded cubes with the following properties. The conditional density
on each cube relative to uniform measure lies in $[k^{-1},k]$ for a
single finite $k$. For every fixed $a_0>0$, the probability that the
cube containing a random corner has side below $L^{-a_0}$ is
$O(\exp(-cL^{2a_0}))$ for large $L$.
\end{lemma}
\begin{proof}
The three coordinate columns in~\cite[Eq.~(4.17)]{OAI} are orthogonal
and have length $\sqrt3$.
Start with a unit grid and bisect cubes dyadically until the side $a$
and center $c$ first satisfy $a\le c_0/(1+|c|)$, with $c_0$ fixed
and small. Comparison with the parent cube gives
$a\ge c_1/(1+|x|)$ at all points $x$ of the stopped cube.
Ignoring null boundaries gives the claimed partition. In these
coordinates the gradient of the joint log density is bounded by
$C(1+|x|)$ by Lemma~\ref{l:shift}. Thus the density ratio between
any two points of a cube is uniformly bounded. A cube of side less
than $L^{-a_0}$ forces $|x|\ge c_1L^{a_0}-1$; the tail bound in
Lemma~\ref{l:shift} proves the probability estimate.
\end{proof}

\section{Adaptation of the finite-torus proof}\label{sec:transfer}
We establish the following statement by adapting the numbered
components of~\cite{OAI}. Here $T_N$ runs over that paper's finite
periodic tori with side $b_N=3^N$. The torus distance below uses the
maximum norm on shortest periodic representatives.
\begin{proposition}\label{p:torus}
Fix $\sigma>0$, $E\in\R$, $0<s<1/16$, and $q=s/2$. There exist
$A_E<\infty$, $a_E>0$ and $N_E$ such that
\begin{equation}\label{e:torus}
 \E\abs{(H_{T_N}-E)^{-1}_{xy}}^q
 \le A_E e^{-a_E\dist_{T_N}(x,y)}
 \quad (N\ge N_E).
\end{equation}
The site variables in this estimate have their original independent
law $\rho$. The constants $A_E,a_E$ may vary with $E$.
\end{proposition}

The proof uses the passive-matrix and resonant-cell constructions
of~\cite[Sections 3--6]{OAI}, followed by thinning, spatial averaging,
planar vanishing, and annular contraction. We describe the changes in
the local laws and the quantitative inputs they give to each stage.
The Lean companion~\cite{GaussianLean} checks the comparisons on a
single Gaussian hierarchy, including the passage from the resulting
small-return estimate to~\eqref{e:torus}.

\subsection{Auxiliary cells and their corners}
Use an auxiliary design width $H_0>|E|+6$. This puts $E$ in the
interior of the design window required for~\cite[Lemmas 4.1--4.2]{OAI}.
Take the branch construction of Proposition 4.3 with this width:
its bounded interior jitters, its bounded single-side shifts and its
hidden root with centered, cutoff Cauchy residual $\delta$ around the
calibrated real value $c(v)$. All actual entries changed by that branch,
apart from the unchanged corners, range over a fixed compact set
depending on $E$. Gaussian smoothing gives a positive lower bound for
$\rho$ on that set. Relative to the new true product density, the
likelihood bound of Proposition 4.3 therefore gains at most
$\exp(C_E L^2)$ for $O(L^2)$ modified sites. Its original bound
$\exp(CL^3+CL^2\log L)$ still allows acceptance probability
$p_l=\exp(-b_l^6)$. Outside the modified sites keep the true law.
At an actual open cell port the real reference and true site value
differ only by its bounded cutoff residual.

Use the artificial absorption profile $\vartheta\equiv1$ on $\R$.
An artificial probe at $i$ adds the term $-i\tau$ to the diagonal of
the finite matrix being inverted. A mask specifies the sites carrying
these terms. A passive exterior is represented by a complex symmetric
matrix $T$ with $-\operatorname{Im}T\ge0$ after the exterior sites have
been eliminated. This sign is what permits the absorptive estimates
to hold uniformly in the exterior.
Artificial masks now prescribe absence or constant strength $\tau$;
annulus filling, closure, and the final singleton test use only these
masks. The finite-matrix algebra of~\cite[Lemmas 3.1--3.6]{OAI}
allows constant absorption. Absolute continuity handles finite
determinant exceptional sets. No auxiliary bounded-support potential
is identified with the true unbounded disorder.

Assign each physical corner triple the fixed label of
Lemma~\ref{l:boxes}. Coincident triples in the hierarchy use one and
the same label. The branch leaves the \emph{actual conditional law}
of the four corner triples unchanged. Given their labels, translate
their centers into a fixed plateau of the auxiliary design, choosing
$c_0$ so that the translated small boxes fit. Absorb the real diagonal
translations into the arbitrary passive exterior matrix $T$ on the
boundary. Its imaginary part is unchanged; Propositions 5.1 and 6.1
of~\cite{OAI} impose no bound on $\|T\|$. The boundary matrix,
its projected absorption weight
$\rho_B=\|P(\mathcal T-iP)^{-1}k\|^2$ (here $\mathcal T$ is the
passive matrix including the boundary diagonal, $P$ projects onto
the boundary directions coupled to the interior, and $k$ is the
boundary source),
and the transmission amplitudes are the same after this rewriting.
Constant masks preserve the absorption under this translation.
The other side variables still have their auxiliary bounded law.
Declare a label valid at hierarchy level $l$ when its side is at least
$b_l^{-K_0}$, with the exponent $K_0$ of~\cite[Section 7]{OAI}.
Since the cell width is comparable to $b_l$, the translated cubes
then satisfy the polynomial width condition of~\cite[Section 4]{OAI}.
Apply Propositions 5.1 and 6.1 in the translated
uniform-corner boxes. For every nonnegative integrand their uniform
product integrals and the actual conditional-corner integrals are
within factors $k^{4}$ and $k^{-4}$ of one another. Comparing both
sides of each inequality transfers the retained response fraction,
the branch transmission lower bound and the relative cutoff-error
upper bound. Fixed multiplicative constants are absorbed in the
source's exponential estimates.

\subsection{The unrestricted interior bound}
Section 6 also needs an upper bound for arbitrary internal choices
before accepting a parent branch. Fix its passive exterior, boundary
values and source. Let $V$ now denote the finite set of interior sites,
$n=|V|$, and $M=1+\max_{i\in V}|V_i|$. For a possible set $D$ of
internal cell ports use the replacement inverse $G'_D$ of
\cite[Proposition 6.2]{OAI}, which restores the true diagonal and
raises those port strengths to one. Put
$X_D=\|(G'_D)_{VV}E_D\|_{\rm HS}^2$, where $E_D$ includes $D$ into $V$.
The three deterministic estimates in that proof give the following
explicit modification.
\begin{enumerate}
\item The diagonal replacement $\Delta_D$ has norm at most $C_E M$.
The squared replacement bound therefore costs
$\exp(C_E(1+L))M^2$.
\item The internal block $H'_V$ has norm at most $C_E M$. The boundary
identity
$M_c(G'_D)_{PV}E_D=E_D-H'_V(G'_D)_{VV}E_D$ and the original lower
singular-value bound on the deterministic coupling $M_c$ bound the
squared boundary-field norm by $C_EM^2(|D|+X_D)$.
\item The normalized source identity in Proposition 6.2 multiplies
this bound by $C_E\rho_B$. Summing the replacement bound over all
$D\subset V$ gives a pointwise envelope independent of which internal
configuration the hierarchy selected.
\end{enumerate}
Thus an envelope for the sum of squared transmissions is
\[
 e^{C_E(1+L)}\rho_B \sum_{D\subset V} M^4 (|D|+X_D).
\]
It remains to integrate $M^4(|D|+X_D)$. By the Gaussian upper tail in
Lemma~\ref{l:shift}, the measure $M^4\prod_{i\in V}\rho(v_i)\,dv_i$
is dominated by $\exp(Cn)$ times a product of centered Gaussian
densities with a fixed larger variance. Indeed increasing that variance
absorbs the fourth power of the largest coordinate. Ward's inequality
in Proposition 6.2 yields
$X_D\le\Tr\operatorname{Im}(G'_D)_{VV}$. Conditional on the other
diagonals, each corresponding imaginary diagonal resolvent entry
integrates against one Gaussian density to at most $\pi$ times its
maximum. This is the one-site Poisson-kernel integral for a passive
Schur complement; a strictly positive imaginary regularization and
Fatou cover real boundary values. All absorptions in this replacement
are independent of the potential being integrated. Summing over the
$n$ sites and $2^n$ subsets proves the required integrated upper
bound $\exp(C_E(1+L)^C)\rho_B$.

\subsection{The hierarchy and its energy limit}
The rejection step in~\cite[Proposition 7.1]{OAI} uses the exact
likelihood normalized given the four corner labels. Our branch changes
neither that conditioning law nor the independence of eligible
disjoint tiles. The conditional hidden root therefore still has exactly
the cutoff Cauchy law of Lemma 7.2. In the proof of the parent
alternative (Lemma 7.4), an upper estimate uses true single-side
variables and a lower estimate uses bounded branch side variables.
Condition on the common corner values. Compare an independent draw
of bounded branch sides with the true Gaussian-smoothed coordinates:
Lemma 5.2, applied on the fully absorbed side coordinates of $P$, gives
\[
 \rho_{B,{\rm true}}
 \le (1+C_E+\max_{\rm side}|V_i|)^2\rho_{B,{\rm branch}} .
\]
The conditional expectation of the squared factor over the true
sides is $O_{E,\sigma,B}(1+\log(2+L))$ by the Gaussian tail. The
branch-side draw is independent conditional on the corners. This
factor fits in the allowed upper envelope. The invalid-label
probabilities of Lemma~\ref{l:boxes} fit the original summable
ancestor bound. The charge estimate of Lemma 7.5 and the two-pass
energy comparison of Theorem 7.3 thus use their original scale costs.

In the generic observation estimate of~\cite[Lemma 8.1]{OAI}, the
potential exceptional set is Lebesgue-null in a fixed finite cube.
The deterministic quantile of the observation constant is taken
\emph{after} that cube size is chosen. In the projected screening
estimate (Proposition 8.2), all real changes on tested rows are
actual accepted-root changes with bounded residuals. The commutator
with a scalar spatial cutoff involves the bounded hopping only.
In the fixed-square approximation for Proposition 8.5 there are
finitely many masks; the true Dirichlet determinant is a nonzero
polynomial, and the limit is dominated by unitarity. None of these
steps needs a uniform bound on all true site values. Independence of
local prospective tests, rare ancestor estimates, crossing costs and
spatial averaging then retain the hypotheses of Propositions 8.3--8.7.
In particular the expected scattering energy per unit area of the
source's affine test data has a limit $d_n$ at each fixed stage $n$,
and $d=\lim_{n\to\infty}d_n$ exists.

The genuinely two-dimensional input is the logarithmic-capacity
argument of~\cite[Proposition 9.1]{OAI}. Its boundary change of law
translates at most $M_0'=O((M_0R)^2)$ independent entries by $t$ on an
annulus, with $|t|\le W C_0/R$ and fixed $W,C_0,M_0$. Conditional on
the offset and the test tile, the sites to be shifted are fixed before
testing the configuration. By Lemma~\ref{l:shift} the product
likelihood ratio has squared $L^2$ norm at
most $\exp(KM_0't^2)$, uniformly in all subsequent scales. This
allows exactly the original transfer of negligible label failures.
The recomputed hierarchy agrees on unthinned cells away from the
annulus; a change of a distant ancestor's validity is covered by its
summable tail and the $L^2$ bound. Because $\vartheta=1$, all edges
of the artificial barrier satisfy its absorption floor
deterministically. The analytic disk test and the submean
contradiction in Lemmas 9.2--9.5 then give $d=0$. The Gaussian
versions of the two pass comparisons used here are described
below.

\subsection{Closing the artificial annulus}
For the mixture domination of~\cite[Lemma 10.2]{OAI}, fix the output
sample and use the sign of $t$ for which $-t\sum_i g'(x_i)\ge0$.
On that half of $[-c/R,c/R]$ the product shifted density relative to
the true density is at least $\exp(-KM t^2/2)$ by
Lemma~\ref{l:shift}, for $M=O(R^2)$. The Cauchy shift used to close
the probes gives this half-interval probability at least $c'/(1+C_0)$,
as required. The barrier event in Lemma 10.3 is now certain and its
minimum profile is one. Consequently all tilted-law estimates used
only for the complement of that event are unnecessary. The geometric
cutoff, small return in Lemma 10.4, and independent resampling
factorization apply with the fixed floor one. The masks remain
constant or absent under resampling or adding annular probes.
Proposition 10.5 gives the contraction uniformly in large torus size.

For the two endpoint probes, condition on their independent bounded
components $Y_1,Y_2$ and on the remaining sites. Absorb $Y_1,Y_2$
in the arbitrary fixed real two-site Schur matrix. The mean and
half-difference of the two remaining Gaussians are independent.
Condition on the half-difference and integrate the inverse $r$th
power of distance to either eigenvalue over the common Gaussian shift.
Specifically, if $T$ is the Gaussian midpoint with density $\phi$,
then $\sup_{\lambda\in\R}\E|T+\lambda|^{-r}
\le 1+2\|\phi\|_\infty/(1-r)$ for $0<r<1$. Summing over the two
eigenvalues bounds the $r$th moment of the resolvent norm. This is (10.16)'s
two-site bound with the Gaussian law; the one-site bound is identical.
The endpoint determinant identity and Cauchy--Schwarz give
\eqref{e:torus}. This concludes the changes required for
Proposition~\ref{p:torus}.

\subsection{The Gaussian multiscale comparison and its formal proof}
The accepted-root comparison uses the cutoff Cauchy law conditional
on the exact marks and exposed exterior. The parent comparison
uses the same frozen far matrix and incident column for the true and
selected parent configurations. Their upper and lower responses
therefore use the same boundary weight. The product over the
remaining coordinates retains both marks at the parent. Integrating
over the exterior and the corner labels gives the one-level
comparison for the original marked Gaussian sample, with a
summable error. The parent step is implemented in
\path{NativeParentPhysicalTransfer.lean}.

On the hierarchy chosen by these comparisons, fixed-stage screening
gives the required spatial limits. The compact first pass bounds the
probability of large annular transmission. The second pass applies
the estimate to an adjusted affine voltage. Its change is determined
by the intermediate open response, which can be exposed without
revealing the tested root's hidden residual. This allows the
comparison on the same sample and gives the small-deficit bound
used by the disk argument. The ordered short-moment and signed
comparisons supply the inputs to the vanishing proof. The spatial
limit, the thinning estimates, and the vanishing conclusion are
then assembled on this hierarchy. The small-return estimate and the
endpoint argument give Proposition~\ref{p:torus}.

The main module of the Lean companion exports the following
declarations.
\begin{quote}\small
\path{GaussianAnderson.gaussian_bounded_additive_localization}\par
\path{GaussianAnderson.pure_gaussian_localization}
\end{quote}
For pure Gaussian disorder the sole hypothesis is $\sigma>0$.
The conclusion \path{ManuscriptLocalization} includes the
full-spectrum bound and the dynamical and spectral conclusions
of Theorem~\ref{t:all}.

\section{From fixed energy to the unbounded spectrum}\label{sec:energy}
We now use only~\eqref{e:torus} and classical finite-volume
fractional-moment results. Set $p=q/2$. For $Q=[-R,R]^2$ choose a
torus of side greater than $8R$ in~\eqref{e:torus}. Write
$\Gamma(Q)$ for the nearest-neighbor bonds crossing its boundary.
Removing these bonds in the resolvent identity gives, for an inner
boundary site $u$,
\[
 G_Q(0,u)=G_T(0,u)+
 \sum_{\substack{(v,w)\in\Gamma(Q)\\v\notin Q,\ w\in Q}}
 G_T(0,v)G_Q(w,u).
\]
All inverses exist almost surely at the fixed energy. Spectral
averaging over one site and summing the diagonal spectral projections
give
$\Prob(\dist(E,\operatorname{spec}H_Q)<t)\le2\|\rho\|_\infty |Q| t$.
Integrating this estimate and the bound $1$ yields
$\E\|G_Q(E)\|^q\le C_{\rho,q}|Q|^q$. Subadditivity at exponent
$p$ and Cauchy--Schwarz in each product give
\begin{equation}\label{e:box}
 \max_{u\in\partial_{\rm in}Q}\E|G_Q(0,u;E)|^p
 \le A_E^{1/2} e^{-a_E R/2}
   (1+C_{\rho,q}|\Gamma(Q)|\,|Q|^{q/2}).
\end{equation}

For the site law at hand, condition R1(1) of~\cite{ASFH} follows
from bounded density. We also check its R2($p$) decoupling assumption
for the unbounded distribution. Write $\langle z\rangle=1+|z|$.
All inverse factors $\langle a\rangle/|V-a|$, $a\in\C$, have
uniformly bounded moments of any order $r<1$, even after multiplying
the integrand by a fixed polynomial weight in $|V|$. Indeed
$\langle a\rangle\le(1+|V|)(1+|V-a|)$, and the weighted density is
bounded. On the other hand $|V-b|/\langle b\rangle\le1+|V|$.
Cauchy--Schwarz and $2p<1$ now bound
\[
 \E\left[\left(
 \frac{\langle a\rangle}{|V-a|}
 \frac{|V-b|}{\langle b\rangle}
 \frac{\langle c\rangle}{|V-c|}\right)^p\right]
\]
uniformly in $a,b,c$. The expected $p$th power of the first factor
and that of the product of the last two are each bounded below.
For the latter, integrate over a fixed real interval on which the
density has a positive minimum and delete a short interval about
$\operatorname{Re} b$. If $|b|$ is large the normalized numerator
already has a fixed floor on the entire interval. All normalized
inverse factors are bounded below there. Undoing normalization
proves R2($p$), formula (1.7) of~\cite{ASFH}.

The finite-volume criterion (1.13) of~\cite[Theorem 1.2]{ASFH} tests
\[
 b_Q(E)=\bigl(1+D_{p,\rho}|\Gamma(Q)|\bigr)^2
 \sum_{(w,v)\in\Gamma(Q),\,w\in Q}
 \E|G_Q(0,w;E)|^p < 1 .
\]
The disorder coefficient is absorbed into $\rho$. At each fixed
real $E$ where the torus estimate holds, \eqref{e:box} makes this quantity less than $1/4$ for
some finite $Q$. For this fixed box the moments are continuous in
the energy: the resolvent is almost surely continuous at $E$, and
the same Wegner bound at exponent $q>p$ ensures uniform integrability.
There is thus an open interval about $E$ on which the criterion is
at most $1/2$. The only continuity used is that of a moment in a fixed
finite box.

For large $|E|$, $\E|V-E|^{-p}\le C\langle E\rangle^{-p}$ by
the inverse-moment estimate above. Taking $Q=\{0\}$ in the same
criterion gives
\[
 b_{\{0\}}(E)=4(1+4D_{p,\rho})^2\,\E|V-E|^{-p}.
\]
Thus one box has $b_{\{0\}}(E)\le1/2$ on both tails $|E|\ge E_0$,
for some finite $E_0$. This last calculation uses only the site law.
Applying~\cite[Theorem 1.2 and Eq.~(A.6)]{ASFH} on the open set
$F=\{|E|>E_0\}$ gives the first assertion of
Proposition~\ref{p:bulk} by exhaustion: variation on an open set is
lower semicontinuous, by testing against compactly supported continuous
functions in that set of supremum norm at most one.
By Proposition~\ref{p:torus}, finitely many of the interior intervals
cover $[-E_0,E_0]$. For a fixed test box the rate and prefactor
in~\cite[Theorem 1.2]{ASFH} are uniform under this strict bound.
Taking the weakest rate and largest constant
in their finite-volume conclusions gives, for every finite
Dirichlet region $\Omega$, fixed sites $x,y\in\Omega$ and every real $E$,
\begin{equation}\label{e:metric}
 \E|G_\Omega(x,y;E)|^p\le C'
 \exp\bigl(-c'\min\{|x-y|_1,\dist(x,\partial\Omega)+
 \dist(y,\partial\Omega)\}\bigr).
\end{equation}

\section{Spectral measures and transport}\label{sec:spectral}
The metric in~\eqref{e:metric} permits slow propagation along a
finite box's boundary. For a fixed pair $x,y$, however, a centered
cube exhaustion eventually has the ordinary distance $|x-y|_1$.
Use the finite-volume spectral-measure inequality (A.6) from the
proof of~\cite[Theorem A.1]{ASFH} on $F=\R$. This bounds expected
total variation on $F$ by a fixed positive power of the supremum
over $E\in F$ of the fractional moment for that pair in that box,
times a constant independent of the box and the pair. The unbounded
$F$ form of their proof uses uniform conditional density and a bounded
positive fractional moment of the site law. Both hold here.
The spectral measures of the exhaustions converge against compactly
supported continuous functions by strong resolvent convergence on the
finite-support core. Total variation on $\R$ is lower
semicontinuous under that convergence. Fatou's lemma and
\eqref{e:metric} give~\eqref{eq:efc}.

Write $K_t(x,y)=\langle\delta_x,e^{-itH}\delta_y\rangle$.
For every $k\ge0$ and fixed $y$, unitarity and~\eqref{eq:efc} imply
\[
 \E\sup_{t\in\R}\sum_{x\in\Z^2}(1+|x-y|_1)^k |K_t(x,y)|^2
 \le\sum_x (1+|x-y|_1)^k C e^{-m|x-y|_1}<\infty .
\]
Taking $k=1$ gives almost surely uniform spatial tails: the mass
outside radius $R$ is at most $(1+R)^{-1}$ times the time supremum
of that first moment. The site orbit is therefore precompact by
finite-dimensional approximation. The pure-point subspace of a
self-adjoint operator consists of the vectors with precompact
unitary orbit. Intersecting over the countably many starting sites
gives pure-point spectral type. For each $x$,
$\sum_y e^{m|x-y|_1/2}|\mu_{xy}|(\R)<\infty$ almost surely, by
Tonelli. Thus all columns of every point spectral projection decay
exponentially. If one eigenvalue had multiplicity greater than one,
two columns would be linearly independent fast-decaying eigenfunctions.
Klein and Molchanov's theorem for independent bounded-density
disorder excludes this almost surely~\cite{KM}. Finally, nearly
constant boxes of arbitrarily large side occur almost surely about
every rational constant $a$. Indeed, for each integer $L$, an
$L$-square on which $|V_i-a|<L^{-1}$ has positive probability, and
there are infinitely many independent disjoint trials. Intersect these
events over $a\in\mathbb Q$ and $L$. On such a square the normalized
constant vector extended by zero has residual for $H-(a+4)$ of norm
at most $L^{-1}+O(L^{-1/2})$, since the hopping residual is supported
within one step of the boundary. Weyl's criterion gives $a+4$ in the
spectrum. Taking the closure yields $\R$.

\section{A necessary box size at the Gaussian band center}

The finite-volume test above gives a concrete target at weak disorder:
for each fixed $\sigma$, exhibit one square whose boundary sum at
$E=0$ is small. The clean square has an exact zero eigenspace. Rare
Gaussian samples in which all sites give it a nearly constant shift
already impose a lower bound on the size of a successful square.

\begin{proposition}\label{p:resonance}
Take $Y=0$, $0<p<1$, and an odd $n\ge3$. For the $n$-square with
Dirichlet boundary, let $x$ be its center and $w$ a corner. Put
$r=\Prob(|Z-1|\le1/16)$ for a standard normal $Z$. If
$0<\sigma\le 1/[2(n+1)^3]$, then
\[
 \E|G_{Q}(x,w;0)|^p\ \ge\
 \frac{r^{\,n^2}}{[2\sigma(n+1)]^p}.
\]
Consequently, for any fixed exponent $p$ admissible in the box test and all sufficiently small
$\sigma$, every centered odd square passing the test $b_Q(0)<1$
has side larger than
$\sqrt{p\log(1/\sigma)/(2|\log r|)}$.
\end{proposition}
\begin{proof}
Set $N=n+1$, $m=N/2$, and take $x=(m,m)$, $w=(1,1)$ in
$Q=\{1,\ldots,n\}^2$. For the clean adjacency $A$, set
$u_j(t)=\sqrt{2/N}\sin(\pi jt/N)$, $1\le j<N$.
The zero eigenspace is spanned by
$u_j\otimes u_{N-j}$, because $\cos(\pi j/N)$ is strictly decreasing
for these indices. Write $P$ for its orthogonal projector.
Since $u_{N-j}(t)=(-1)^{t+1}u_j(t)$ and
$u_j(m)^2=(2/N)\mathbf1_{\{j\ {\rm odd}\}}$,
\[
 |P_{xw}|=\frac{2}{N}\sum_{j\ {\rm odd}}u_j(1)^2=\frac1N,
 \qquad P_{xx},P_{ww}\le \frac2N.
\]
The first and last rows of the sine transform are orthogonal. Hence
the odd and even indices carry equal mass in the sum of $u_j(1)^2$.
For either diagonal
bound use $\sum_j u_j(t)^2=1$ and $\max_j u_j(t)^2\le2/N$.
Every nonzero eigenvalue has modulus at least
$4\sin(\pi/(2N))\sin(\pi/N)\ge8/N^2$ by the cosine sum formula.
Thus $R=\sigma(A+\sigma I)^{-1}$ satisfies $\|R\|=1$ and
$\|R-P\|\le1/(8N)$ under the stated bound on $\sigma$.
In particular $\|R\delta_x\|,\|R\delta_w\|\le2/\sqrt N$.

On the event $|Z_i-1|\le1/16$ at every site, write
$D=\operatorname{diag}(Z_i-1)$. The inverse identity
$\sigma H_Q^{-1}=R-RD(I+RD)^{-1}R$ changes the $(x,w)$ entry of $R$
by at most $4/(15N)$. Consequently
$|\sigma G_Q(x,w;0)|\ge(1-1/8-4/15)/N\ge1/(2N)$.
The event has probability $r^{n^2}$. For sides up to the displayed
logarithmic bound, $r^{n^2}\ge\sigma^{p/2}$ and the smallness
condition on $\sigma N^3$ holds uniformly as $\sigma\downarrow0$.
The lower bound on the moment then tends uniformly to infinity.
This corner contributes at least once to $b_Q(0)$ with prefactor at
least one. For the one-site square the moment is
$c_p(\sigma)$, which also diverges. This proves the size restriction.
\end{proof}

The size restriction quantifies how the finite-square test at zero
energy changes in the weak-disorder limit. The all-strength proof
allows the box chosen at each fixed $\sigma$ to grow as
$\sigma\downarrow0$.

\paragraph{Provenance.}
Sayed Barez directed this project. OpenAI language models were used
to develop the Gaussian transfer, check the substitutions in
separate sessions, prepare the manuscript, and formalize the
localization argument in Lean. The project notes credit the
semiconvexity approach for the Gaussian convolution to the project
coordinator. The multiscale construction is due to~\cite{OAI}.
The direct strong-disorder calculation and the finite-square
resonance estimate were developed during preparation of the
manuscript. The Gaussian Lean companion~\cite{GaussianLean}
verifies the main localization theorem. The independent Lean
artifact released with the uniform-model preprint covers that
model's almost-sure spectral set~\cite{Lean}.

\end{document}